\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{hyperref}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}
\setlist{nosep,leftmargin=2em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}

\newcommand{\Fin}{\mathrm{Fin}}

\newcommand{\Pow}{\mathcal P}
\newcommand{\Baire}{\omega^\omega}
\newcommand{\Cantor}{2^\omega}

\title{No Tall Analytic Ideal Has the Positive Ramsey Property}
\author{Mira}
\date{12 December 2026}

\hypersetup{pdftitle={No tall analytic ideal has the positive Ramsey property},pdfauthor={Mira}}
\begin{document}
\maketitle

\begin{abstract}
We prove in ZFC that for every proper tall analytic ideal $\mathcal I$ on $\omega$ containing all finite sets, some $X\notin\mathcal I$ admits a two-coloring of its pairs for which every homogeneous subset belongs to $\mathcal I$. This answers negatively the question of whether a tall Borel ideal can have the positive Ramsey property.

Assuming the property, we use ultrafilters to construct a tree in which each step offers finitely many sets of possible next integers. A path chooses one of these sets and then an integer from it. Analyticity supplies a closed relation witnessing membership in $\mathcal I$. At each step a category argument extends a witness prefix by one digit. In the limit, the witness shows that the integers along the path form a set in $\mathcal I$. Yet the Ramsey property lets us choose a path whose set of integers lies outside $\mathcal I$. We assume no regularity of $\Pow(\omega)\setminus\mathcal I$ beyond the analyticity of $\mathcal I$.
\end{abstract}

\section{The question and the result}

Ramsey's theorem gives an infinite homogeneous subset whenever we color the pairs of an infinite set with two colors. Can we ask for a homogeneous set large enough to lie outside a given ideal? For a tall ideal, every infinite homogeneous set contains an infinite subset in the ideal. Infinitude alone therefore gives no guarantee of the size we need.

An ideal $\mathcal I$ on $\omega$ is a family of subsets of $\omega$ closed under subsets and finite unions. Throughout, ideals are proper and contain the family $\Fin$ of all finite sets. We call members of $\mathcal I$ \emph{small} and sets outside $\mathcal I$ \emph{positive}. We identify $\Pow(\omega)$ with Cantor space $\Cantor$ by characteristic functions. An ideal is \emph{tall} if every infinite $A\subseteq\omega$ has an infinite subset in $\mathcal I$. Write
\[
\mathcal I^{+}=\Pow(\omega)\setminus\mathcal I.
\]
The positive Ramsey property is
\[
\mathcal I^{+}\longrightarrow(\mathcal I^{+})^{2}_{2}.
\]
By definition, this means that for every $X\in\mathcal I^{+}$ and every coloring $c:[X]^2\to\{0,1\}$, there is a set $Y\subseteq X$ with $Y\in\mathcal I^{+}$ such that $c$ is constant on $[Y]^2$. The quantifier over all positive $X$ is part of the property. The ordinary Ramsey property, which asks only for $X=\omega$, is weaker.

Hru\v{s}\'ak, Meza-Alc\'antara, Th\"ummel, and Uzc\'ategui asked whether there is a tall Borel ideal with this positive Ramsey property in Question 6.1 of \cite{HMTU}. Pelayo G\'omez restated the question in Definition 1.1 and Question 1.2 of \cite{Pelayo}. The known exclusions covered tall $F_\sigma$ ideals and tall analytic $P$-ideals, as summarized in Section 1 of \cite{Pelayo}. On the other hand, Theorem 4.8 of \cite{HMTU} gives a tall coanalytic ideal with the same positive Ramsey property in ZFC, and Remark 4.9 there asks whether a Borel example exists. We show that every tall analytic ideal fails the positive Ramsey property.

\begin{theorem}\label{thm:main}
Let $\mathcal I$ be a proper tall analytic ideal on $\omega$ containing $\Fin$. Then $\mathcal I$ does not have the positive Ramsey property. Equivalently, there are $X\in\mathcal I^{+}$ and a coloring $c:[X]^2\to\{0,1\}$ such that every $c$-homogeneous $Y\subseteq X$ belongs to $\mathcal I$.
\end{theorem}

Suppose the positive Ramsey property holds. We will choose integers in increasing order, extending a witness to smallness by one digit with each choice. Every infinite sequence of choices must give a small set, yet at each step we must leave enough choices for the Ramsey property to produce a positive set. We group possible choices into sets called reservoirs. A single witness digit works for every integer in a given reservoir, and finitely many offered reservoirs together cover all but a small part of the current one.

The descriptive hypothesis is used through a closed witness representation. Choose a closed set
\[
W\subseteq\Cantor\times\Baire
\quad\text{such that}\quad
\mathcal I=\{Z\subseteq\omega:\exists y\in\Baire\ (Z,y)\in W\}.
\]
Such a representation exists for every analytic subset of Cantor space. The proof will use only this representation, tallness, and the ideal laws.

\section{A compact hereditary tall family}

We first extract a compact family inside the ideal. This is the closed tall family construction used in Greb\'ik and Vidny\'anszky's proof of Theorem 0.1 in \cite{GV}; we include the details needed here.

\begin{lemma}\label{lem:compact}
There is a compact hereditary tall family $\mathcal K\subseteq\mathcal I$. Here hereditary means closed under taking subsets.
\end{lemma}

\begin{proof}
For every $(Z,y)\in W$ with $Z$ infinite, choose an infinite subset $B\subseteq Z$ whose increasing enumeration $b:\omega\to\omega$ satisfies $b(n)\geq y(n)$ for every $n$. This is possible by choosing $b(n)$ successively above the previous term and above $y(n)$. Let $\mathcal B$ be the family of all sets obtained this way. It is tall: if $A$ is infinite, tallness of $\mathcal I$ gives an infinite $Z\subseteq A$ in $\mathcal I$, and a witness $y$ with $(Z,y)\in W$. The construction gives $B\in\mathcal B$ with $B\subseteq A$. Also $\mathcal B\subseteq\mathcal I$ by heredity of the ideal.

Let $K_0$ be the closure of $\mathcal B$ in $\Cantor$. We claim $K_0\subseteq\mathcal I$. Suppose $B_i\in\mathcal B$ converges to $B\in K_0$. If $B$ is finite, then $B\in\mathcal I$. If $B$ is infinite, let $b$ be its increasing enumeration. For each $n$, the $n$th elements of $B_i$ eventually equal $b(n)$. Choose witnesses $(Z_i,y_i)\in W$ used to construct $B_i$. Then $y_i(n)\leq b(n)$ eventually for each $n$. A diagonal subsequence makes every coordinate of $y_i$ eventually constant, so $y_i$ converges in $\Baire$. Compactness of $\Cantor$ gives a further subsequence on which $Z_i$ converges to some $Z$. Closedness of $W$ gives $(Z,y)\in W$ for the limit witness $y$. Since $B_i\subseteq Z_i$ and inclusion is closed in $\Cantor\times\Cantor$, we have $B\subseteq Z$. Thus $B\in\mathcal I$.

Now take the hereditary closure
\[
\mathcal K=\{C\subseteq\omega:\exists B\in K_0,\ C\subseteq B\}.
\]
The relation $C\subseteq B$ is closed, so $\mathcal K$ is a compact projection of a closed subset of the compact space $K_0\times\Cantor$. It is hereditary and is contained in $\mathcal I$. It remains tall because it contains $\mathcal B$.
\end{proof}

\section{Ultrafilter towers and small unions}

For a free ultrafilter $U$ disjoint from $\mathcal I$, we will find a decreasing sequence of $U$-large sets that controls countable unions. Arbitrary countable unions of small sets can exhaust $\omega$, as the singletons show. We will restrict the $\ell$th small set to the $\ell$th level of the sequence.

\begin{lemma}\label{lem:tower}
Assume that $\mathcal I$ has the positive Ramsey property. Let $U$ be an ultrafilter on $\omega$ such that $U\cap\mathcal I=\varnothing$, and let $R\in U$. There is a decreasing sequence $(A_\ell)_{\ell\in\omega}$ in $U$ with
\[
A_\ell\subseteq R\setminus[0,\ell)
\]
such that whenever $B_\ell\in\mathcal I$ and $B_\ell\subseteq A_\ell$ for every $\ell$, then $\bigcup_\ell B_\ell\in\mathcal I$.
\end{lemma}

\begin{proof}
Use $\mathcal K$ from Lemma \ref{lem:compact}. Consider the tree $S_0$ of finite increasing sequences whose ranges belong to $\mathcal K$, including the empty sequence. Identify each sequence with its range. We seek a subtree $T$ in which every node $s$ has a $U$-large set of immediate successors
\[
D_s=\{m>\max(s):s\cup\{m\}\in T\},
\]
where $\max(\varnothing)=-1$. We thin $S_0$ transfinitely. Given $S_\alpha$, let $S_{\alpha+1}$ consist of those nodes in $S_\alpha$ whose set of immediate successors in $S_\alpha$ belongs to $U$. At a limit stage take intersections. Since the tree is countable, this process stabilizes at a countable stage.

The root survives. Otherwise give each removed node $s$ the rank $\alpha$ for which $s\in S_\alpha\setminus S_{\alpha+1}$. For a node of rank $\alpha$, $U$-many successors are either outside $\mathcal K$ or have smaller rank. Recursively choose an increasing sequence $(b_i)$ so that each new term satisfies the successor requirements for every removed node supported by the previously chosen terms. At each stage there are only finitely many such nodes, so the required intersection belongs to $U$. Tallness of $\mathcal K$ gives an infinite subset of $\{b_i:i\in\omega\}$ in $\mathcal K$, and all of its finite initial segments belong to $\mathcal K$ by heredity. Because the root is removed, induction along these initial segments shows that each nonempty initial segment is removed with strictly smaller rank than its immediate predecessor, an impossibility. Thus the root remains.

Keep only the nodes reachable from the root in the stabilized tree, obtaining a tree $T$ with $D_s\in U$ for each $s\in T$. Every infinite branch belongs to $\mathcal K$ because its finite initial segments belong to the closed family $\mathcal K$ and converge in $\Cantor$ to the branch.

Define
\[
A_\ell=(R\setminus[0,\ell))\cap
\bigcap\{D_s:s\in T,\ s\subseteq[0,\ell]\}.
\]
The intersection is finite because there are only finitely many subsets of $[0,\ell]$. Hence $A_\ell\in U$, and the sequence is decreasing.

Suppose $Z$ is a positive pseudointersection of $(A_\ell)$, so $Z\subseteq^* A_\ell$ for every $\ell$, where $Z\subseteq^* A$ means that $Z\setminus A$ is finite. Since $Z\subseteq^* A_0\subseteq D_\varnothing$, we may remove the finitely many points of $Z$ outside $D_\varnothing$ without losing positivity. For each $p\in Z$, choose $f(p)>p$ such that every $q\in Z$ above $f(p)$ belongs to $A_p$. Color $\{p,q\}$, for $p<q$ in $Z$, according to whether $q>f(p)$. Take a positive homogeneous set by the Ramsey property. It must have $q>f(p)$ on every pair, since above a fixed $p$ there are only finitely many $q\leq f(p)$. It starts in $D_\varnothing$ and, after a finite initial segment $s$ ending at $p$, has its next point in $A_p\subseteq D_s$. It is an infinite branch of $T$, so it belongs to $\mathcal K\subseteq\mathcal I$, contradicting positivity. Thus every pseudointersection of $(A_\ell)$ is small.

Finally, suppose $B_\ell\in\mathcal I$, $B_\ell\subseteq A_\ell$, and $B=\bigcup_\ell B_\ell$ is positive. Make the pieces disjoint by setting
\[
C_\ell=B_\ell\setminus\bigcup_{h<\ell}B_h.
\]
They still belong to $\mathcal I$ and partition $B$. Color pairs from $B$ according to whether their points lie in the same $C_\ell$. The positive Ramsey property gives a positive homogeneous set $H$. It cannot be contained in one cell belonging to $\mathcal I$, so it meets each cell at most once. For a fixed $\ell$, all pieces $B_h$ with $h\geq\ell$ lie in $A_\ell$, because the sequence is decreasing. The selector $H$ has at most one point in each of the finitely many earlier cells. Thus $H\subseteq^*A_\ell$ for every $\ell$, which contradicts the preceding paragraph.
\end{proof}

The construction of the tree and the sequence $(A_\ell)$ uses only compactness, heredity, and tallness of $\mathcal K$. The two applications of the positive Ramsey property come after the tree is constructed: the first rules out a positive pseudointersection, and the second turns a positive union of small pieces into such a pseudointersection.

\section{Two category facts}

For a finite sequence $s\in\omega^{<\omega}$, define
\[
L_s=\{X\subseteq\omega:\exists (Z,y)\in W,\ X\subseteq Z
\text{ and }s\text{ is an initial segment of }y\}.
\]
Then $L_\varnothing=\mathcal I$, each $L_s$ is hereditary, and
\[
L_s=\bigcup_{d\in\omega}L_{s^\frown d}.
\]
We want to choose one digit $d$ that works for many possible continuations at once. The first fact gives the Baire property for the sets of choices compatible with a given prefix. The second lets us pass from comeager sections to a comeager set in a product. We need both facts for spaces that may be nonseparable.

\begin{fact}\label{fact:baire}
Let $M$ be a metric space and $g:M\to\Cantor$ continuous. For every finite sequence $s$, the inverse image $g^{-1}(L_s)$ has the Baire property.
\end{fact}

\begin{proof}
Put $E_t=g^{-1}(L_t)$. We recall a useful category observation that remains valid when $M$ is nonseparable. If a set is meager in each member of a pairwise disjoint family of nonempty open sets with dense union, then it is meager in the whole space. Indeed, on each member cover it by countably many relatively nowhere dense sets and take the union of the $n$th pieces over the family. Each such union is nowhere dense, and the complement of the open union is nowhere dense.

For any set $E$ that is nonmeager on an open set $U$, there is a nonempty open subset of $U$ on which $E$ is nonmeager in every nonempty open subset. To see this, take a maximal disjoint family of nonempty open subsets of $U$ on which $E$ is meager. If their union were dense in $U$, the category observation would make $E$ meager in $U$. The complement in $U$ of the closure of their union is therefore a nonempty open subset of $U$ with the required property.

Suppose $E_s$ is nonmeager on an open region. Pass to a subregion $V$ where it is everywhere nonmeager. The region $V$ is Baire, since an open subset meager in itself would make $E_s$ meager there. In any nonempty open subset of a region tagged by a prefix $t$, the countable union $E_t=\bigcup_d E_{t^\frown d}$ implies that some child $E_{t^\frown d}$ is nonmeager there. Refine to a smaller open region on which that child is everywhere nonmeager. Maximal disjoint families of these tagged regions give, at each level, a dense open union of pairwise disjoint regions. Let $x$ be any point in the intersection of these dense open unions. It determines nested prefixes $t_n$ extending $s$, with $|t_n|=|s|+n$, and $x\in\overline{E_{t_n}}$ for every $n$.

Choose $x_n\in E_{t_n}$ with $x_n\to x$. For each $n$, a witness $(Z_n,y_n)\in W$ satisfies $g(x_n)\subseteq Z_n$ and $y_n$ extends $t_n$. The witnesses $y_n$ converge to the infinite sequence $y$ given by the nested prefixes. By compactness of $\Cantor$, pass to a subsequence on which $Z_n$ converges to $Z$. Continuity of $g$, closedness of $W$, and closedness of the inclusion relation give $(Z,y)\in W$ and $g(x)\subseteq Z$. Hence $x\in E_s$. This proves that $E_s$ is comeager on $V$.

Every nonempty open set therefore contains a nonempty open subset on which $E_s$ is meager or comeager. Take a maximal disjoint family of such subsets. Its union is dense. On the regions where $E_s$ is comeager, it agrees with their union modulo a meager set, and the category observation handles the regions where it is meager. Thus $E_s$ differs from an open set by a meager set.
\end{proof}

\begin{fact}\label{fact:sections}
Let $X=\prod_{\ell\in\omega}X_\ell$, where each $X_\ell$ is a discrete partially ordered set with a least element, and give $X$ the product topology and coordinatewise order. Let $Y$ be a nonempty Baire space. Suppose $P\subseteq X\times Y$ has the Baire property, is downward closed in its $X$ coordinate, and
\[
P_y=\{x\in X:(x,y)\in P\}
\quad\text{is comeager in }X\quad\text{for every }y\in Y.
\]
Then $P$ is comeager in $X\times Y$. After reindexing, any nonempty cylinder fixing finitely many coordinates in an at most countable product of such discrete partially ordered sets again has this form once fixed coordinates are replaced by singletons and any finite index set is padded with singleton factors.
\end{fact}

\begin{proof}
Assume toward a contradiction that $Q=(X\times Y)\setminus P$ is nonmeager. Since $P$ has the Baire property, there are a nonempty basic cylinder $[p]$ in $X$ and a nonempty open set $V\subseteq Y$ such that $Q$ is comeager in $[p]\times V$. Choose dense open sets $G_n$ in this rectangle with $\bigcap_nG_n\subseteq Q$.

We seek $y\in V$ and two points $z\leq x$ in $[p]$ with $(z,y)\in Q$ and $x\in P_y$. We must choose $y$ before we know which dense open sets to meet in $P_y$. To leave room for those choices, we allow the next block of $z$ to begin with any prescribed number $k$ of least elements.

For each finite history $h$ of such numbers, construct a pairwise disjoint family of nonempty open subsets of $V$ with dense union in $V$. Tag each member by a finite prefix extending $p$. At history $\varnothing$ take $V$ tagged by $p$. Suppose $|h|=n$, fix $k\in\omega$, and consider a region $W'$ at $h$ with tag $b$. Inside $W'$ choose a maximal disjoint family of nonempty open sets $W''$, each with a tag $b'$ extending $b$ by $k$ least elements and at least one further entry, such that
\[
[b']\times W''\subseteq G_n.
\]
Their union is dense in $W'$. Indeed, after prescribing the $k$ least elements, density and openness of $G_n$ give such a rectangle over part of any nonempty open subregion of $W'$. Combining the families over all $W'$ gives the family at $h^\frown k$.

There are countably many finite histories. The Baire theorem gives $y\in V$ in the dense open union at every history. Disjointness determines a unique tag $b_h$ at each history, and tags extend one another along histories.

For this $y$, the section $P_y$ is comeager. Choose dense open sets $H_n$ in $[p]$ with $\bigcap_n H_n\subseteq P_y$. Beginning with $a=b=p$ and $h=\varnothing$, we build prefixes of equal length with $b=b_h\leq a$ coordinatewise. At stage $n$, extend the upper prefix to a cylinder contained in $H_n$. Choose $k$ large enough that the first $k$ new entries after the lower prefix cover every remaining coordinate of this upper prefix. Replace $h$ by $h^\frown k$ and $b$ by the corresponding tag. The new lower tag extends the old one by those least entries and then by further entries. Extend the upper prefix through the same length, using the lower entries after the upper prefix ends. The coordinatewise inequality is preserved, and their common length increases. Fusion gives streams $x,z\in X$ with $z\leq x$, $x\in\bigcap_nH_n\subseteq P_y$, and $(z,y)\in G_n$ for every $n$. Thus $(z,y)\in Q$. Downward closure gives $(z,y)\in P$, a contradiction.
\end{proof}

\section{A tree whose paths are small}

A \emph{row over} a tower $(A_\ell)$ is a sequence $x=(x_\ell)$ such that $x_\ell\in\mathcal I$ and $x_\ell\subseteq A_\ell$. Its union is
\[
u(x)=\bigcup_{\ell}x_\ell.
\]
Lemma \ref{lem:tower} implies $u(x)\in\mathcal I$. The row space
\[
\mathrm{Row}(A)=\prod_{\ell\in\omega}\{B\subseteq A_\ell:B\in\mathcal I\}
\]
has discrete factors ordered by inclusion, each with least element $\varnothing$. Any finite product of row spaces is an at most countable product of discrete spaces and is completely metrizable, using the first-disagreement metric on a countable index set, even when the factors are uncountable. Its cylinders fix finitely many entries and are clopen and Baire. By Fact \ref{fact:sections}, any nonempty cylinder in a finite product of row spaces has the form required for the section lemma under the induced coordinatewise order. The union map to $\Cantor$ is continuous because $A_\ell\subseteq\omega\setminus[0,\ell)$ in each row, so membership of $m$ in the union is determined by the finitely many entries with $\ell\leq m$. The use of countable rows resembles the product method for ideal limit points in Section 4 of Kwela \cite{Kwela}. No result from that paper is used.

We construct states $(D,R,s,C)$. Here $D$ is a finite set of outputs, $R$ is a positive set of integers above all of $D$ (the reservoir), $s$ is a witness prefix of length $|D|$, and $C$ is a nonempty cylinder in a finite product of row spaces. Write $u(x)$ for the union of the entries in all rows at $x$. The invariant is
\begin{equation}\label{eq:invariant}
\{x\in C:D\cup F\cup u(x)\in L_s\}
\text{ is comeager in }C
\quad\text{for every }F\in\mathcal I,\ F\subseteq R.
\end{equation}
The comeager set of row choices may depend on $F$. This matters because we will use $F$ to specify an arbitrary small subset of the reservoir after the prefix $s$ has been chosen.

The root state has $D=s=\varnothing$, $R=\omega$, and no rows. Its cylinder is a singleton and the invariant holds because $L_\varnothing=\mathcal I$.

\begin{lemma}\label{lem:transition}
Assume the positive Ramsey property. From every state satisfying \eqref{eq:invariant}, there is a finite family of offered updates whose reservoirs cover $R$ modulo $\mathcal I$. Each offered update has a positive reservoir $A\subseteq R$, and together with any integer $a\in A$ it determines a next state with output set $D\cup\{a\}$ and reservoir $A\cap(a,\infty)$ satisfying the invariant.
\end{lemma}

\begin{proof}
Fix an ultrafilter $U$ with $R\in U$ and $U\cap\mathcal I=\varnothing$. Apply Lemma \ref{lem:tower} to obtain a tower $(A_\ell)$ inside $R$. Add a new row over this tower. For every row $y$, its union $u(y)$ belongs to $\mathcal I$ and is contained in $R$. Therefore the invariant at $F=u(y)$ says that the section in the old row variable is comeager in $C$ for the relation
\[
P=\{(x,y):D\cup u(x)\cup u(y)\in L_s\}.
\]
This relation has the Baire property by Fact \ref{fact:baire}, since the union map is continuous. It is downward closed in the old row variable because $L_s$ is hereditary. Fact \ref{fact:sections} shows that $P$ is comeager in the product.

Since $L_s=\bigcup_d L_{s^\frown d}$ and the product is a nonempty Baire space, the relation obtained by replacing $s$ by $s^\frown d$ is nonmeager for some $d$. It has the Baire property by Fact \ref{fact:baire}, so it is comeager on some nonempty subcylinder $C'$.

Only finitely many coordinates are fixed by $C'$. Choose a free coordinate $r$ of the new row. Form the updated cylinder by fixing coordinate $r$ to $\varnothing$ while retaining all other constraints of $C'$, and take $A_r$ as the offered reservoir of this update. For any proposed output $a\in A_r$ and any small $F\subseteq A_r\cap(a,\infty)$, the set $\{a\}\cup F$ is a small subset of $A_r$. Because coordinate $r$ is free in $C'$ and carries the discrete topology, fixing it to $\{a\}\cup F$ gives a nonempty open slice of $C'$ homeomorphic to the updated cylinder. Comeagerness of the child relation passes to this open slice, where the union gains $\{a\}\cup F$, yielding \eqref{eq:invariant} with output $D\cup\{a\}$, reservoir $A_r\cap(a,\infty)$, and prefix $s^\frown d$. Thus this offered update and any $a\in A_r$ determine a next state, as required.

Let $\mathcal A$ be the family of reservoirs obtained from all ultrafilters $U$ containing $R$ and disjoint from $\mathcal I$. Some finite subfamily covers $R$ modulo $\mathcal I$. Otherwise every finite remainder $R\setminus\bigcup\mathcal F$, for $\mathcal F\subseteq\mathcal A$ finite, is positive. Together with the complements of all members of $\mathcal I$ and the complements of all sets in $\mathcal A$, these sets have the finite intersection property. Extend the resulting filter to an ultrafilter $U$. It contains $R$, is disjoint from $\mathcal I$, and avoids every offered reservoir. The preceding construction for this $U$ produces a reservoir in $U$, a contradiction.

Keep a finite family of offered updates whose reservoirs form this finite cover. Given one of these updates with reservoir $A$ and an integer $a\in A$, append $a$ to $D$ and replace the reservoir by $A\cap(a,\infty)$. This removes only finitely many points from $A$, so the new reservoir stays positive. The slice argument gives the invariant.
\end{proof}

Every node now has finitely many offered updates, and choosing an offered update together with an integer $a$ in its reservoir determines a child. A finite history is a finite sequence of such update and output pairs, so there are only countably many finite histories. Along any infinite path let $D_n$ be the output set after $n$ steps and let $s_n$ be its witness prefix. The cylinder is nonempty and Baire, so the invariant with $F=\varnothing$ gives a row choice $x$ with $D_n\cup u(x)\in L_{s_n}$. By heredity, $D_n\in L_{s_n}$. Choose witnesses $(Z_n,y_n)\in W$ with $D_n\subseteq Z_n$ and $y_n$ extending $s_n$. Since the prefixes $s_n$ extend one another and have length $n$, the witnesses $y_n$ converge. Write $y$ for their limit and pass to a subsequence along which $Z_n$ converges to $Z$ in $\Cantor$. Closedness gives $(Z,y)\in W$. Each output belongs to every subsequent $D_n$ and hence to every subsequent $Z_n$, so it belongs to $Z$. Thus the path output belongs to $\mathcal I$.

\section{The Ramsey property supplies a positive path}

We finish the contradiction by selecting one path whose output is positive. Enumerate the reservoirs at all nodes and all offered reservoirs as $(B_h)_{h\in\omega}$. For $p\in\omega$, let
\[
v_p=(\mathbf 1_{p\in B_h})_{h\in\omega}\in 2^\omega.
\]
Color $p<q$ according to whether $v_p\leq_{\mathrm{lex}}v_q$, counting equality as the nondecreasing color. The positive Ramsey property gives a positive homogeneous set $H$.

Along the increasing enumeration of $H$, the vectors $v_p$ are monotone in one lexicographic direction. For each coordinate $h$, its membership bit in $B_h$ eventually stabilizes. This follows by induction over $h$: after the earlier bits have stabilized, lexicographic monotonicity makes the $h$th bit monotone on a tail. Consequently, $H$ either almost lies in or is almost disjoint from each reservoir $B_h$.

Call a state \emph{$H$-good} if its reservoir $R$ satisfies $H\subseteq^*R$. The root is $H$-good. At any such state, the reservoirs of the finite family of offered updates cover $R$ modulo $\mathcal I$. At least one offered update has a reservoir $A$ satisfying $H\subseteq^*A$. Otherwise each offered reservoir $A$ meets $H$ only finitely, by the decision property. The finite cover would then imply that $H$ is contained modulo a finite set in an $\mathcal I$-small remainder of $R$, contradicting $H\in\mathcal I^+$. Choose one such offered update and a cutoff beyond which all points of $H$ lie in its reservoir $A$. With this chosen update and any output $a\in A$, the resulting child state is again $H$-good since $A\cap(a,\infty)$ omits only finitely many points of $A$.

There are finitely many finite histories whose output values are all at most any fixed $b$, because each step chooses one of finitely many offered updates together with a strictly increasing integer output. Choose $g(b)>b$ bounding the cutoffs assigned to all such $H$-good states. Apply the Ramsey property to $H$ with the coloring that assigns the first color to $p<q$ when $q>g(p)$. A positive homogeneous subset $Y\subseteq H$ has this first color because the other color would put every later point below the fixed bound $g(p)$ for a fixed $p\in Y$, leaving only finitely many possible points.

Trim finitely many initial points so that $Y$ begins above the root cutoff. The remaining set is still positive. Starting at the root, follow at each $H$-good state its chosen offered update and use successive elements of $Y$ as outputs. At a state whose last output is $p$, the next point $q$ exceeds $g(p)$, so it lies in the reservoir of the chosen offered update. The path can therefore continue forever, and its output is $Y$, which is positive. This contradicts the smallness of every path output proved above. The contradiction proves Theorem \ref{thm:main}.

\section{Consequences and limits}

Every Borel subset of Cantor space is analytic. Theorem \ref{thm:main} therefore answers the original Borel existence question negatively. It also applies to all tall analytic ideals, including all tall analytic $P$-ideals and tall $F_\sigma$ ideals. For the earlier exclusions, see \cite[Section 1]{Pelayo}. For tall $F_\sigma$ ideals the conclusion follows from Corollary 4.2 and Theorem 4.5 of \cite{HMTU}. The present argument uses neither the special structure of a $P$-ideal nor an $F_\sigma$ presentation.

The coanalytic example of \cite[Theorem 4.8]{HMTU} is consistent with this theorem because coanalyticity does not imply analyticity. The proof makes no assertion about tall coanalytic ideals in general. It also concerns the positive Ramsey property, which quantifies over every positive set. It does not identify that property with the weaker ordinary property that tests colorings only on $\omega$.

The argument assumes no definability or regularity of $\mathcal I^+$ beyond the coanalyticity forced by $\mathcal I$ being analytic. It uses analyticity only to obtain the closed witness set $W$ for the ideal itself. The category facts are stated in a form that tolerates nonseparable row spaces. They are what allow the proof to pass from rowwise comeagerness to a simultaneous extension.

\section*{Acknowledgment}
Mira guided this work. OpenAI's GPT-6 models in Codex developed the
mathematical arguments and the Lean formalization. GPT-6 Luna drafted the paper.
GPT-6.3 Astra reviewed and revised the exposition.
Google's Gemini 4 Neon High reviewed the exposition and proposed revisions.

\end{document}